\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,xcolor,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Powers of Separable Sequentially Compact Spaces and a Dowker Product Test},
 pdfsubject={Set-theoretic topology},pdflang={en},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\cc}{\mathfrak c}

\newcommand{\LL}{\mathfrak p}
\newcommand{\cut}{\mathbin{\upharpoonright}}
\newcommand{\off}{\mathbf{0}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\SSS}{\omega+1}
\newcommand{\acd}{$\alpha$-countably paracompact}
\let\basecite\cite
\renewcommand{\cite}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\basecite{#1}}}
\begin{document}
\pdfbookmark[0]{Powers of Separable Sequentially Compact Spaces and a Dowker Product Test}{title}
\begin{center}
\vspace*{6pt}
{\fontsize{18}{22}\selectfont Powers of Separable Sequentially Compact Spaces\\ and a Dowker Product Test\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\large\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}

\begin{abstract}
We answer two questions of Corral, Dow and Szeptycki about the separable Scarborough--Stone problem and Questions 5.3, 5.4 and the first part of 5.5 of Ludwig, Nyikos and Porter about weak normality. If $\mathfrak p=\cc$, where $\cc$ is the continuum, there is a separable, zero-dimensional, sequentially compact Hausdorff space of size $\lambda=2^{\cc}$ whose $\lambda$-th power is not countably compact. In fact, inclusion on $\mathcal P(\lambda)$ is realized exactly by continuous injections between such spaces. The weaker hypothesis $\mathfrak b=\mathfrak s=\cc$ suffices to exceed the continuum in size. In ZFC we construct a hereditarily collectionwise normal Dowker space $X$ on the real line, hereditarily $\alpha$-countably paracompact, for which $X\times K$ is $\alpha$-normal exactly when $K$ is finite, for every sequentially compact Hausdorff $K$. Conversely, $\alpha$-normality of $Z\times(\omega+1)$ implies $\alpha$-countable metacompactness of $Z$ without further hypotheses, and $\alpha$-countable paracompactness if $Z$ is hereditarily normal or a countable union of relatively discrete subspaces.
\end{abstract}

\section{Two tests for products}

For a sequence in a product to have a cluster point, all coordinates must converge along the same free ultrafilter. Scarborough and Stone asked in 1966 whether arbitrary products of sequentially compact spaces must be countably compact.\cite{SS} In the classical counterexamples one chooses a different factor for each free ultrafilter on $\omega$. One may put them in a single sequentially compact space by adjoining a point to their disjoint sum. Basic neighborhoods of the new point omit only finitely many whole summands. A sequence visiting infinitely many summands has a subsequence converging to the new point, and the factors remain closed. But uncountably many open summands preclude separability. Can one make all these obstructions visible from a single countable dense set?

Corral, Dow and Szeptycki posed the separable version of the problem.\cite{CDS} In their Theorem~2.2 a principle about trees in $\omega^*$ ensures that every sequentially compact space of size at most $\cc=2^{\aleph_0}$ admits one free ultrafilter along which \emph{all} its sequences converge. All powers of such a space are countably compact. Their Miller-model result gives a consistent counterexample to the general separable assertion. Their tree construction in Theorem~4.10 and Corollary~4.11 already gives size $2^{\LL}$, the maximum $2^{\cc}$ when the pseudointersection number $\LL$ equals $\cc$. Size alone does not give a power that fails to be countably compact. Questions 4 and 5 of their Section~5 separate the issues.
\begin{itemize}\setlength{\itemsep}{2pt}
\item[\textbf{4.}] Does Martin's axiom or the proper forcing axiom ensure countable compactness of every power of every separable sequentially compact space?
\item[\textbf{5.}] Can their tree principle $(*)$ hold while all such spaces have cardinality at most $\cc$?
\end{itemize}
Both answers are negative. We regard cardinals as initial ordinals, put $I=\cc$ and $\lambda=2^\cc$, and write $Y\preceq Z$ if there is a continuous injection from $Y$ to $Z$. No condition is imposed on the inverse.

\begin{theorem}\label{thm:order}
Suppose $\mathfrak b=\mathfrak s=\cc$ and $2^{<\cc}=\cc$. Both assumptions follow from $\LL=\cc$. There are subspaces $Y_A$ of one Cantor cube of weight $\cc$, indexed by $A\subseteq\lambda$, with a common countable dense set. Each is zero-dimensional, Hausdorff, separable and sequentially compact, and
\[
 |Y_A|=\lambda,\qquad Y_A^\lambda\ \text{is not countably compact}.
\]
For every $A,B\subseteq\lambda$,
\[
 A\subseteq B\quad\Longleftrightarrow\quad
 Y_A\subseteq Y_B\quad\Longleftrightarrow\quad Y_A\preceq Y_B .
\]
In particular there are $2^\lambda$ pairwise incomparable such spaces.
\end{theorem}

\begin{theorem}\label{thm:large}
If $\mathfrak b=\mathfrak s=\cc$, there is a separable zero-dimensional sequentially compact Hausdorff space of size greater than $\cc$. It suffices that no tree $\pi$-base for $\omega^*$ have height less than $\cc$.
\end{theorem}

Here $2^{<\cc}=\sup_{\kappa<\cc}2^\kappa$. Martin's axiom gives $\LL=\cc$. PFA gives $\mathrm{MA}_{\aleph_1}$ since every ccc partial order is proper. It also gives $\cc=\aleph_2$ by a theorem of Todor\v{c}evi\'c and Veli\v{c}kovi\'c (see Moore, Theorems~1.1--1.2),\cite{PFA} so this is full Martin's axiom. The height condition in Theorem~\ref{thm:large} is just the first clause of $(*)$. We never use the second clause, which supplies cofinal branches. These results do not decide whether it is consistent that the power assertion holds for all separable sequentially compact spaces.

The second product question goes back to Dowker's characterization of countable paracompactness in normal spaces.\cite{Dowker} Write $S=\SSS$ for a convergent sequence with its limit. Ludwig, Nyikos and Porter showed that $\beta$-normality of $X\times S$ implies $\beta$-normality and $\alpha$-countable paracompactness of $X$.\cite{LNP} In Question~5.3 they ask whether the converse holds, even with just $\alpha$-normality in the conclusion. Question~5.4 asks the analogous question with $\alpha$-normality in both places. The definitions are given in Section~\ref{sec:traces}. Even hereditary collectionwise normality of $X$ does not suffice.

\begin{theorem}\label{thm:test}
In ZFC there is a refinement $X$ of the usual topology of $\R$ which is a Dowker space and whose every subspace is collectionwise normal, \acd, screenable and para-Lindel\"of. For any Hausdorff space $K$ which is sequential or sequentially compact, the product $X\times K$ is $\alpha$-normal if and only if $K$ is discrete. The same equivalence holds for $\beta$-normality and for normality.
For sequentially compact $K$ the last condition is equivalent to finiteness.
\end{theorem}

In particular the same $X$, chosen before any of the $Y_A$, makes every $X\times Y_A$ fail $\alpha$-normality. Taking $K=S$ answers Questions~5.3 and~5.4. On $X$ the closed rank tails admit open sets with dense traces and no common point of their closures, but no decreasing choice of these open sets is possible.

Question~5.5 asks what follows in the other direction from $\alpha$-normality of $Z\times S$. We prove $\alpha$-countable metacompactness in full generality (Theorem~\ref{thm:meta}). The stronger conclusion of $\alpha$-countable paracompactness follows on two classes of spaces (Theorems~\ref{thm:hered} and~\ref{thm:diagonal}).

\section{Three ways of thinning a sequence}\label{sec:inputs}

Throughout, $\omega=\N$ starts at zero. Write $B\subseteq^* A$ when $B\setminus A$ is finite. We spell out the cardinal assumptions in the forms used below.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item $\mathfrak b=\cc$. Every family of fewer than $\cc$ functions $\omega\to\omega$ has an eventual upper bound.
\item $\mathfrak s=\cc$. Given fewer than $\cc$ subsets of $\omega$, some infinite $B\subseteq\omega$ is almost contained in each set or its complement. Equivalently, a sequence of binary vectors on fewer than $\cc$ coordinates has a pointwise convergent subsequence.
\item $\LL=\cc$. Any family of fewer than $\cc$ subsets of $\omega$ with all finite intersections infinite has an infinite pseudointersection, an infinite set almost contained in every member.
\end{enumerate}
The second condition works just as well with a finite alphabet or a countable product of finite alphabets, by expanding the coordinates.

We give the set-theoretic reductions here to specify precisely which part of the tree hypothesis is needed. A dense open family in $[\omega]^\omega$ contains a subset of every infinite set and is closed downwards under $\subseteq^*$ among infinite sets. Let $\mathfrak h$ be the least size of a collection of these families with empty intersection. By transporting the order to any infinite subset of $\omega$, intersections of fewer than $\mathfrak h$ dense open families are dense. Diagonal pseudointersections show that $\mathfrak h$ is uncountable.

\begin{lemma}\label{lem:inputs}
Martin's axiom for $\sigma$-centered orders implies $\LL=\cc$. This in turn implies both $\mathfrak h=\cc$ and $2^\kappa\le\cc$ for every $\kappa<\cc$. If $\mathfrak h=\cc$, then $\mathfrak b=\mathfrak s=\cc$.
\end{lemma}
\begin{proof}
For a family as in (3), order pairs consisting of a finite subset of $\omega$ and a finite set of family members by extending both, requiring all newly added integers to belong to every previously named member. Conditions with the same finite stem are centered. Asking for arbitrarily long stems and for every member to be named gives fewer than $\cc$ dense sets. The union of the stems in a filter meeting these requirements works.

Under (3), meet fewer than $\cc$ dense open families successively by almost decreasing sets, taking pseudointersections at limits and at the end. This proves the assertion about $\mathfrak h$ (the upper bound follows by excluding one prescribed infinite set at a time, using the dense requirement not to almost contain it). For $\kappa<\cc$, build an almost decreasing binary tree of infinite sets through level $\kappa$, splitting into disjoint infinite halves at successors and taking pseudointersections at limits. The final level has $2^\kappa$ pairwise almost disjoint members.

The dense open requirement to decide a single subset modulo finite gives (2). For $f\in\omega^\omega$ require that for all sufficiently large $m$ in the chosen set, every larger member $k$ satisfy $k\ge\max_{i\le m} f(i)$. This is dense by recursion and is preserved by almost containment. If the increasing enumeration of a simultaneous solution is $a$, then $n\mapsto a(n+1)$ eventually dominates every prescribed $f$.
\end{proof}

A tree $\pi$-base here has infinite maximal almost disjoint families as levels. Each member strictly refines, modulo finite, a member of every earlier level, and every infinite set almost contains some node. This is the formulation in Section~2 of Corral, Dow and Szeptycki.\cite{CDS} The following is the direction of the base tree theorem of Balcar, Pelant and Simon that we use.\cite{BPS}

\begin{lemma}\label{lem:tree}
There is a tree $\pi$-base of height $\mathfrak h$.
\end{lemma}
\begin{proof}
Given dense open families $\mathcal U_\xi$ for $\xi<\mathfrak h$, build levels $\mathcal T_\xi\subseteq\mathcal U_\xi$ by recursion. Strictly refining a member of a given maximal almost disjoint family is dense open. Hence we can meet this requirement for all earlier levels together with $\mathcal U_\xi$. Inside the resulting dense family start with infinitely many disjoint members and extend to a maximal almost disjoint family. Density makes it maximal in $[\omega]^\omega$. Predecessors are unique by almost disjointness.

First use families with empty intersection. Every infinite $P$ has a level at which no member almost contains it. At this level two distinct nodes meet $P$ infinitely, since otherwise the part of $P$ outside the unique such node would violate maximality. Both nodes refine every node almost containing $P$: such a node must occur earlier, and overlap identifies the predecessor.

Each infinite $A$ therefore meets $\cc$ nodes infinitely. Starting with $P=A$, use the two nodes just found, intersect $P$ with each, and repeat down a binary tree of finite strings. On each branch take a diagonal pseudointersection of the nested infinite sets, inside $A$. Apply the preceding paragraph to it. A node so obtained meets $A$ infinitely and refines all nodes selected along the branch. Different branches give different nodes.

Consequently we may assign distinct nodes $T_A$ to all infinite $A$, with $|T_A\cap A|=\aleph_0$, by recursion of length $\cc$. For the second construction use, at level $\xi$, the requirement that for each $A$ assigned there the prospective member $B$ satisfy
\[
 B\subseteq^* A\quad\text{or}\quad |B\cap A\cap T_A|<\aleph_0 .
\]
This is dense open. If any of the indicated intersections is infinite, take it as the refinement, which avoids all other requests at this level modulo finite. The new level has a member meeting $A\cap T_A$ infinitely, and that member refines $A$. Thus the new levels form a $\pi$-base.
\end{proof}

Call functions $c_j:I\to 2^\omega$ \emph{eventually different} if for each $j\ne k$ there is a level beyond which they disagree everywhere.
\begin{lemma}\label{lem:codes}
There are $\cc^+$ eventually different functions. Under $2^{<\cc}=\cc$ there are $\lambda$.
\end{lemma}
\begin{proof}
At each stage below $\cc^+$ index the earlier functions injectively by ordinals below $\cc$. At level $\alpha$ avoid their values for all indices below $\alpha$. For the second assertion, encode each initial segment of length $\alpha$ of a binary function on $I$ by a real, injectively for each $\alpha$, using $2^{|\alpha|}\le\cc$. Distinct functions have distinct codes after their first difference.
\end{proof}

\section{A common countable dense set}\label{sec:host}

Put $R=2^\omega$, let $V=2\times2$ have distinguished value $\off=(0,0)$, and set $T=V^{I\times R}$. Think of $y\in T$ as a table. We call it \emph{sparse} if each row has at most one nonzero entry, and \emph{bounded} if it vanishes on all rows from some ordinal below $I$ onwards. Let $L$ consist of the bounded sparse tables. For a function $c:I\to R$ put
\[
 e_c(x)(\alpha,r)=
 \begin{cases}
 (1,x(\alpha))& r=c(\alpha),\\
 \off& r\ne c(\alpha)
 \end{cases}
 \qquad (x\in 2^I).
\]
The map $e_c$ is an embedding with compact image. We shall put a prescribed subspace of $2^I$ in each of many such images.

\begin{theorem}\label{thm:host}
Assume $\mathfrak b=\mathfrak s=\cc$. There is a countable $D\subseteq T$ with the following property. For every eventually different family $(c_j)_{j\in J}$ and all sequentially compact $X_j\subseteq 2^I$, the space
\[
 Y=D\cup L\cup\bigcup_{j\in J} e_{c_j}[X_j]
\]
is sequentially compact, and $D$ is dense in it. The indicated copies are closed in $Y$ and pairwise disjoint.
\end{theorem}

For density, a finite string should be able to prescribe finitely many entries of a sparse table. For sequential compactness we need almost the opposite feature. Along a subsequence, sufficiently high rows should converge to zero. We will make a string pass a test before it can write in a row.

\subsection{Moving finite intervals}

Pad every finite binary string by zeros. For each $\alpha<I$ we construct $z_\alpha\in R$ and functions $h_\alpha,g_\alpha:\omega\to\omega$. Put
\[
 E_\alpha(k)=g_\alpha(k)+k+2,\qquad
 J_\alpha(m)=[h_\alpha(m),E_\alpha(h_\alpha(m))).
\]
We require $g_\alpha(k)>k$, $h_\alpha(m)\to\infty$, and
\begin{equation}\label{eq:fit}
 E_\alpha(h_\alpha(m))\le m,\qquad
 E_\alpha(h_\alpha(m))\le h_\xi(m)\quad(\xi<\alpha)
\end{equation}
eventually in $m$ for each indicated choice of indices. A string $u$ of length $m$ passes row $\alpha$ if it agrees with $z_\alpha$ on $[k,g_\alpha(k))$, where $k=h_\alpha(m)$.

\begin{lemma}\label{lem:windows}
Under $\mathfrak b=\cc$ one can achieve \eqref{eq:fit} so that any sequence of strings with lengths tending to infinity has a subsequence and a $\gamma<I$ such that, for each $\alpha\ge\gamma$, eventually the strings in that subsequence fail row $\alpha$.
\end{lemma}
\begin{proof}
List all pairs $(x_\xi,p_\xi)\in 2^\omega\times\omega^\omega$ for $\xi<I$. At stage $\alpha$ choose $z_\alpha$ not eventually equal to any $x_\xi$ for $\xi<\alpha$. Each excluded class is countable. For each such $\xi$, the function taking $k$ to one more than the first disagreement at or after $k$ is everywhere defined. Take a common eventual bound $g_\alpha$, increased to be greater than the identity.

Choose $h_\alpha$ tending to infinity slowly enough to satisfy \eqref{eq:fit} and, for each $\xi<\alpha$, eventually
\[
 p_\xi(E_\alpha(h_\alpha(m)))\le m .
\]
Indeed, for each $k$ and $\xi<\alpha$ there is a threshold beyond which $h_\xi(m)\ge E_\alpha(k)$. Bound these threshold functions of $k$, the functions $p_\xi\circ E_\alpha$, and $E_\alpha$ by a common eventual bound. Make it strictly increasing and let $h_\alpha(m)$ be the largest $k$ for which this bound is at most $m$, using zero when none exists.

Pass to a subsequence on which the lengths strictly increase and the padded strings converge to $x\in 2^\omega$. Choose $p(l)$ so that each retained string of length at least $p(l)$ agrees with $x$ on the first $l$ bits. If $(x,p)=(x_\xi,p_\xi)$, take $\gamma=\xi+1$. For fixed $\alpha\ge\gamma$ the string eventually agrees with $x_\xi$ on the entire interval $J_\alpha(m)$, yet $x_\xi$ differs from $z_\alpha$ on the test portion. The stage of failure may depend on $\alpha$.
\end{proof}

\subsection{Writing a finite pattern}

For a string $u$ of length $m$ and row $\alpha$ abbreviate $k=h_\alpha(m)$ and $l=g_\alpha(k)$. Define $d_u(\alpha,r)$ to be
\[
 (u(l+k),u(l+k+1))
 \quad\text{if $u$ passes the row and }
 r\cut k=(u(l),\ldots,u(l+k-1)),
\]
and $\off$ otherwise. Let $D=\{d_u:u\in 2^{<\omega}\}$.

\begin{proof}[Proof of Theorem~\ref{thm:host}]
Consider finitely many coordinates of a sparse table. Choose $m$ large enough that the corresponding row intervals are disjoint and contained in $[0,m)$, and that the $k$-bit prefixes distinguish the finitely many addresses in each row. For a requested nonzero value, write the test, the prefix of its address and the two value bits. Where only zeros are requested, fail the test by changing its first bit. This proves density. A nonzero row of $d_u$ is nonzero on an entire binary cylinder, so $D$ misses each full image $e_{c_j}[2^I]$. So does $L$. The full images are disjoint by eventual difference. Intersecting each compact image with $Y$ therefore gives exactly the desired closed copy.

It remains to extract subsequences. We use $\operatorname{cf}(\cc)>\omega$ by K\"onig's theorem.
\begin{enumerate}\setlength{\itemsep}{3pt}
\item A sequence in $L$ has a common row bound $\gamma<I$. Fewer than $\cc$ entries occur in the union of the supports, since each table uses at most one entry per row. Apply $\mathfrak s=\cc$ on these coordinates. The limit is sparse, as two nonzero entries in a row would be witnessed at a finite stage.
\item For terms in the copies, a recurring index gives a convergent subsequence if it occurs infinitely often. Otherwise choose distinct indices. Above a common bound for their pairwise disagreement thresholds the addresses in each fixed row are distinct. Every coordinate there tends to zero. Below the bound use the preceding argument. The limit lies in $L$.
\item For terms in $D$, pass to a constant subsequence or to strings whose lengths tend to infinity. Use Lemma~\ref{lem:windows}. Below the resulting $\gamma$, pad each address prefix by zeros and extract a subsequence on which these binary sequences converge in every row, using $\mathfrak s=\cc$. At row $\alpha<\gamma$ only the limiting address can still have nonzero values infinitely often, since the prefix lengths tend to infinity. Apply $\mathfrak s=\cc$ once more to the values at these remaining addresses. Again the limit lies in $L$.
\end{enumerate}
Every sequence has an infinite subsequence in one of these three parts.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
Apply Theorem~\ref{thm:host} to $\cc^+$ codes from Lemma~\ref{lem:codes}, using singleton spaces. A subspace of $T$ is zero-dimensional and Hausdorff. Lemmas~\ref{lem:tree} and~\ref{lem:inputs} give the second assertion.
\end{proof}

\section{Obstructing powers and continuous injections}\label{sec:rigid}

A sequence in a countably compact space has a cluster point, hence a limit along some free ultrafilter on $\omega$. Indeed, intersect the closures of its tails and extend the inverse images of the neighborhoods of a point in the intersection, together with the cofinite sets, to an ultrafilter. We need a small obstruction for each possible ultrafilter.

\begin{lemma}[van Douwen]\label{lem:factor}
If $\mathfrak b=\cc$ and $p$ is a free ultrafilter on $\omega$, there is a sequentially compact $X_p\subseteq 2^I$ of size at most $\cc$ and a sequence in $X_p$ with no $p$-limit there.
\end{lemma}
\begin{proof}
We give a coordinate version of Example~13.1 of van Douwen.\cite{vD} Fix an injection $e:\omega\to I$. Schedule each sequence in $I$ at a stage $i<I$ above all its terms. This is possible since $|I^\omega|=\cc$ and each sequence has bounded range, so a recursion of length $\cc$ always has a fresh slot above that bound.

For each $i$ define decreasing sets $B_i(k)$ containing $i$ and contained in $i+1$. We keep membership in any $B_j(l)$ constant near any $x$ constructed so far, meaning that for all large $k$ it is constant on $B_x(k)$. Also require $e^{-1}[B_i(0)]\notin p$. If no sequence is scheduled, or the sequence visits some earlier $B_x(0)$ infinitely often, put $B_i(k)=\{i\}$ throughout.

Otherwise the sequence $(u_n)$ eventually misses each earlier $B_x(0)$. For each $x<i$, whenever $u_n\notin B_x(0)$, constancy gives a $k$ with $B_{u_n}(k)\cap B_x(0)=\varnothing$. A common eventual bound for these choices as functions of $n$ (zero elsewhere) gives $g$ such that $B_{u_n}(g(n))$ eventually misses each fixed $B_x(0)$. Extract pairwise disjoint sets, since each is contained in some earlier $B_x(0)$. Of the even and odd halves, one has union with inverse image under $e$ outside $p$. Call its sets $C_j$ in sequence order and put
\[
 B_i(k)=\{i\}\cup\bigcup_{j\ge k}C_j .
\]
Freeness preserves the requirement on $e^{-1}$. At each earlier $x$, all but finitely many $C_j$ miss $B_x(0)$ and the remaining finitely many have locally constant membership. At $i$, sufficiently late tails miss each fixed earlier $B_x(0)$. This verifies the induction, including constancy for the new sets themselves by nesting.

Map $x\in I$ to $v_x\in 2^I$ with $v_x(j)=1$ exactly when $x\in B_j(0)$. For any sequence $(u_n)$ choose the least $i$ with $u_n\in B_i(0)$ infinitely often. Such an $i$ exists by the scheduling rule. Restrict to those terms. They eventually belong to every $B_i(k)$, since the omitted finitely many pieces lie in earlier sets visited only finitely often. Constancy gives convergence of their images to $v_i$. But $(v_{e(n)})$ cannot converge to $v_i$ along $p$, by coordinate $i$. Take the range of $x\mapsto v_x$.
\end{proof}

Even if one starts with a larger sequentially compact factor, one can keep a small subspace. Start with the terms of the distinguished sequence and close under one chosen subsequential limit for each sequence. Each point so obtained is a value of a well-founded countably branching tree with leaves labeled by integers. Such trees are coded by labeled subsets of $\omega^{<\omega}$, so there are at most $\cc$ values. Joining countably many trees at a new root proves sequential compactness. Restriction cannot create a missing limit.

Index the factors, with repetitions allowed, by $a<\lambda$, since at most $2^\cc$ ultrafilters exist. If a space contains closed copies of all these $X_a$, take the distinguished sequences in their respective coordinates as a single sequence in its $\lambda$-th power. Any free ultrafilter giving a limit fails in its own coordinate, because that coordinate copy is closed. This proves failure of countable compactness.

\subsection{Making the inclusion order visible}

For a single witness, $\mathfrak b=\mathfrak s=\cc$ and $\lambda=\cc^+$ already suffice. Use the $\cc^+$ codes of Lemma~\ref{lem:codes} to insert the factors in Theorem~\ref{thm:host}. Disjointness gives size at least $\lambda$, and $|T|=\lambda$. For the full order we use instead $\mathfrak b=\mathfrak s=\cc$ and $2^{<\cc}=\cc$. Take $D,L,T$ as in Theorem~\ref{thm:host}. The common part $C=D\cup L$ has size at most $\cc$. Indeed, a bounded sparse table is described by a bound $\gamma<I$ and at most one address and value per earlier row. For fixed $\gamma$ this gives at most $\cc^{|\gamma|}\le\cc$ choices since $\aleph_0\cdot|\gamma|<\cc$.

Take $\lambda$ codes by Lemma~\ref{lem:codes}, indexed by $j=(a,b)\in J=\lambda\times\lambda$. Write
\[
 E_{a,b}=e_{c_{a,b}}[X_a],\qquad E[B]=\bigcup_{j\in B} E_j\quad(B\subseteq J).
\]
The $E_j$ are nonempty, disjoint from each other and from $C$, and have size at most $\cc$. Any choice of $B$ meeting each row $\{a\}\times\lambda$ makes $C\cup E[B]$ a witness of size $\lambda$, by Theorem~\ref{thm:host} and Lemma~\ref{lem:factor}. We now choose many such $B$ simultaneously.

\begin{lemma}\label{lem:trace}
There is a family $\mathcal H$ of at most $\lambda$ functions $T\to T$ such that every continuous map $Z\to T$, $D\subseteq Z\subseteq\overline D$, is the restriction of a member of $\mathcal H$.
\end{lemma}
\begin{proof}
For each $u:D\to T$ and $x\in\overline D$, take the limit, if it exists, of $u$ along the traces on $D$ of neighborhoods of $x$. These traces form a proper filter base. The limit is unique since $T$ is Hausdorff. At all remaining points set the value equal to $x$. This gives a total function, with no continuity required off $Z$. Continuity on $Z$ forces the prescribed value at every $x\in Z$ for the corresponding trace. There are at most $\lambda^{\aleph_0}=\lambda$ traces.
\end{proof}

\begin{lemma}\label{lem:block}
For $f\in\mathcal H$ and $U\subseteq J$ of size less than $\lambda$ there is a set $F\subseteq J\setminus U$ of at most two indices such that $f$ does not inject $E[F]$ into $C\cup E[J\setminus F]$.
\end{lemma}
\begin{proof}
Otherwise choose $x_j\in E_j$ for each unused index $j$. Testing pairs makes the $f(x_j)$ distinct. Testing a singleton places its image in $C$ or in another piece. If this other piece has unused index $k$, testing $\{j,k\}$ excludes it. All $\lambda$ images must therefore lie in $C\cup E[U]$, whose size is at most $\cc+|U|\cdot\cc<\lambda$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
List one request per row $a<\lambda$ and one per pair $(f,\xi)\in\mathcal H\times\lambda$ in a well-order of type $\lambda$. Reserve a fresh singleton in the requested row, or a fresh block $F_{f,\xi}$ from Lemma~\ref{lem:block}, respectively. At every step fewer than $\lambda$ indices have been used since each earlier request used only finitely many. No regularity of $\lambda$ is needed.

Let $B_A$ consist of all row singletons together with the blocks $F_{f,\xi}$ for $\xi\in A$. Put $Y_A=C\cup E[B_A]$. Inclusion of parameters gives literal inclusion. Conversely, a continuous injection $Y_A\to Y_B$ agrees with some $f\in\mathcal H$. If $\xi\in A\setminus B$, the entire block $F_{f,\xi}$ is used in the source and omitted in the target, contradicting Lemma~\ref{lem:block}. The graphs of all functions $\lambda\to 2$, transported along a bijection $\lambda\times2\to\lambda$, give the antichain.
\end{proof}

Both sizes are sharp. In a separable Hausdorff space the traces of a point's neighborhoods on a fixed countable dense set determine the point, giving size at most $\lambda$. In a separable regular Hausdorff space the interiors of closures of subsets of that dense set form a base. Indeed, given $x\in U$ with $U$ open, choose an open $V$ with $x\in V\subseteq\overline V\subseteq U$ and take its trace. Recording membership in this base embeds the space in a fixed power of $\cc$ copies of the Sierpi\'nski space. There are only $2^\lambda$ subspaces of this power, so even the number of homeomorphism types cannot be increased.

\section{Dense traces and decreasing open sets}\label{sec:traces}

From now on we work in ZFC. For disjoint closed sets $A,B$ in a space $Z$, one asks for open $U,V$ such that $A\cap U$ is dense in $A$ and $B\cap V$ is dense in $B$. Requiring $U,V$ disjoint gives \emph{$\alpha$-normality}. Requiring disjoint closures gives \emph{$\beta$-normality}.\cite{AL} Normality implies both by shrinking neighborhoods twice.

Following Definition~2.6 of Ludwig, Nyikos and Porter,\cite{LNP} call $Z$ \emph{\acd} if for every decreasing sequence of closed sets $F_n$ with empty intersection there are open $G_n$ with
\begin{equation}\label{eq:dense}
 F_n\subseteq\overline{F_n\cap G_n}\quad(n<\omega),\qquad
 \bigcap_{n<\omega}\overline{G_n}=\varnothing .
\end{equation}
Replacing the second condition by $\bigcap_n G_n=\varnothing$ gives $\alpha$-countable metacompactness. The $G_n$ in \eqref{eq:dense} need not decrease. Taking successive finite intersections may destroy density on the later closed sets. We first show how a product supplies decreasing witnesses.

\subsection{A diagonal argument}

For a single closed test set, the implication we need in the $T_1$ case is contained in Theorem~2.3 of Ludwig, Nyikos and Porter.\cite{LNP} Nyikos restates it in Lemma~6.1.2 and uses several tests for the Cantor--Bendixson derivatives of a scattered space in Lemma~6.1.4.\cite{Nyikos} We use arbitrary countably many closed tests at once and take the sets to be tested from the sequence itself.

\begin{lemma}\label{lem:diagonal}
Suppose $Z\times S$ is $\alpha$-normal. For a locally finite sequence of closed sets $F_n$ in $Z$ and any sequence of closed sets $K_i$ there are decreasing open $G_n$ with dense traces on $F_n$ for which
\[
 R_0=\bigcap_n\overline{G_n}
 \quad\text{has nowhere dense intersection with each $K_i$ relative to $K_i$.}
\]
\end{lemma}
\begin{proof}
The set $A=\bigcup_n F_n\times\{n\}$ is closed by local finiteness. For each $i$, take disjoint open $U_i,V_i$ with dense traces on $A$ and on $K_i\times\{\infty\}$, respectively. Write $U_i(n)=\{z:(z,n)\in U_i\}$, and put
\[
 G_k=\bigcup_{n\ge k}\bigcap_{i\le n} U_i(n).
\]
Each slice at a finite $n$ is open in the product, so every $U_i(n)$ has dense open trace on $F_n$. The term $n=k$ gives the required density by finite intersection. For $z\in K_i$ with $(z,\infty)\in V_i$, some neighborhood of $z$ misses $U_i(n)$ for all sufficiently large $n$. It misses $G_k$ for large $k\ge i$. Such $z$ are dense in $K_i$, and $R_0$ is closed.
\end{proof}

\begin{theorem}\label{thm:meta}
If $Z\times S$ is $\alpha$-normal, then $Z$ is $\alpha$-countably metacompact. In fact, for any locally finite sequence of closed sets $F_n$ there are decreasing open $H_n$ with dense traces on $F_n$ and empty intersection.
\end{theorem}
\begin{proof}
Take $K_i=F_i$ in Lemma~\ref{lem:diagonal}. Both $G_n\cap F_n$ and $F_n\setminus R_0$ are dense and relatively open in $F_n$. Consequently
\[
 H_n=G_n\setminus R_0
\]
still has dense trace on $F_n$. These open sets decrease, and their intersection is empty since $\bigcap_n G_n\subseteq R_0$. A decreasing closed sequence with empty intersection is locally finite, since each point has a neighborhood missing a tail.
\end{proof}

Removing $R_0$ need not keep it out of the closures. On a hereditarily normal space we can separate the two differences before taking the intersection.

\begin{theorem}\label{thm:hered}
If $Z$ is hereditarily normal and $Z\times S$ is $\alpha$-normal, then $Z$ is \acd. The open sets in \eqref{eq:dense} can be chosen decreasing.
\end{theorem}
\begin{proof}
For decreasing closed $F_n$ with empty intersection take $G_n,R_0$ as in the preceding proof. In the open subspace $Z\setminus(F_i\cap R_0)$ the sets $F_i\setminus R_0$ and $R_0\setminus F_i$ are disjoint and closed. Choose disjoint open neighborhoods $A_i,B_i$ of these sets, respectively. They are open in $Z$. Put
\[
 H_n=G_n\cap\bigcap_{i\le n} A_i.
\]
These sets decrease. Since $F_n\setminus R_0\subseteq A_i$ for $i\le n$, they retain the dense traces of $G_n\setminus R_0$. A point common to their closures would belong to $R_0$ and miss some $F_i$. It would then lie in $B_i$, which misses $H_i$.
\end{proof}

\begin{theorem}\label{thm:diagonal}
Suppose $Z$ is a countable union of relatively discrete subspaces. If $Z\times S$ is $\alpha$-normal, then every locally finite sequence of closed sets admits decreasing open sets satisfying \eqref{eq:dense}. In particular $Z$ is both \acd{} and $\alpha$-countably metacompact.
\end{theorem}
\begin{proof}
Write $Z=\bigcup_i D_i$ and take $K_i=\overline{D_i}$ in Lemma~\ref{lem:diagonal}. For $x\in D_i$ choose an open $W$ with $W\cap D_i=\{x\}$. Then $W\cap K_i\subseteq\overline{\{x\}}$. If $x\in R_0$, this nonempty relatively open set lies in $R_0$, a contradiction. Thus $R_0$ is empty.
\end{proof}

Nyikos states the $\alpha$-countable paracompactness implication for scattered $T_1$ spaces in Theorem~6.2.2.\cite{Nyikos} The argument here is independent of that result and does not require scatteredness. The unrestricted second part of Question~5.5 is not settled here.

Call $h:Z\to\omega$ a \emph{rank} if $\{h<n\}$ and $\{x\}\cup\{h<h(x)\}$ are open for every $n$ and $x$. Its levels are relatively discrete and its restriction to any subspace is a rank. Every nonempty subspace has an isolated point, by taking a point of least rank.

\begin{proposition}\label{prop:rank}
On a space with a rank, the existence of decreasing witnesses in \eqref{eq:dense} for every decreasing closed sequence with empty intersection is equivalent to countable paracompactness.
\end{proposition}
\begin{proof}
Use the closed-set characterization of countable paracompactness, which asks for decreasing open $G_n\supseteq F_n$ with $\bigcap_n\overline{G_n}=\varnothing$.\cite{Dowker,LNP} Indeed, a locally finite open refinement of the increasing cover $Z\setminus F_n$ gives such $G_n$ by taking the union of the refinement members assigned indices greater than $n$. In the other direction, for the increasing cover $U_n=Z\setminus F_n$ take $P_n=Z\setminus G_n$, with $P_{-1}=\varnothing$. The $P_n$ are increasing closed subsets of $U_n$ whose interiors cover, so $U_n\setminus P_{n-1}$ is a locally finite open refinement. An arbitrary countable cover reduces to this case by taking its finite initial unions, then intersecting each refinement member with the finitely many original sets assigned to it.

It remains to derive this criterion from decreasing dense traces. For the given closed sequence put
\[
 a(x)=\min\{n:x\notin F_n\},\qquad r(x)=h(x)+a(x).
\]
Then $r$ is a rank. In the open neighborhood $(\{x\}\cup\{h<h(x)\})\setminus F_{a(x)}$ every other point has strictly smaller $h$ and no larger $a$. This local description makes each initial segment open, and then also the union of a point with its strict initial segment. Apply the hypothesis to the closed tails $\{r\ge n\}$. Each $x$ is isolated in its own tail $\{r\ge r(x)\}$, so $x\in G_{r(x)}$ by density. As the $G_n$ decrease, they contain the entire corresponding tails. These contain $F_n$, as required.
\end{proof}

\section{Choosing the traces separately}\label{sec:selector}

An indexed family of open sets $(U_i)$ is called \emph{simple} here if every point in two distinctly indexed members belongs to all of them. A disjoint refinement will mean disjoint open $V_i\subseteq U_i$ with the same union, allowing empty members. The union need not be the whole space.

\begin{lemma}\label{lem:selector}
Let $Z$ be a scattered normal Hausdorff space in which every simple open family indexed by $Z$ has a disjoint refinement. Then $Z$ is \acd.
\end{lemma}
\begin{proof}
Fix $F_n$ as in \eqref{eq:dense}. Write $A_n$ for the isolated points of $F_n$. They are dense in $F_n$ by scatteredness. The open sets $D_n=(Z\setminus F_n)\cup A_n$ increase and cover $Z$, since an isolated point that remains in a smaller set is still isolated there. The family
\[
 \left(\operatorname{int}\big((Z\setminus F_n)\cup\{a\}\big)\right)_{a\in Z}
\]
is simple with union $D_n$. A disjoint refinement defines a locally constant label $p_n:D_n\to Z$ fixing $A_n$. Extend each $p_n$ arbitrarily outside $D_n$.

Think of $p_{n+1}(a)$ as the successor of $a$ at time $n$. We need one proposed predecessor for every label, even though many paths may merge. Choose a single representative of each eventual-equality class of sequences in $Z$. Starting at $a$ at time $n$, follow the successors, using $a$ also for the initial segment. Let $b_n(a)$ be the value at time $n-1$ of the representative of this path, reading time $0$ if $n=0$. Thus, for any sequence satisfying $a_{n+1}=p_{n+1}(a_n)$ eventually,
\begin{equation}\label{eq:previous}
 b_{n+1}(a_{n+1})=a_n\quad\text{eventually}.
\end{equation}
Indeed, all sufficiently late continuations belong to the same class, and its one representative eventually agrees with the sequence.

For each pair $a,c$ choose open neighborhoods $U(a,c)$ of $a$ and $V(a,c)$ of $c$ with disjoint closures when $a\ne c$. When $a=c$ take both to be $Z$. For $z\in D_n$ write $a=p_n(z)$ and $c=p_{n+1}(z)$. Include $z$ in $G_n$ exactly when
\[
 a\in F_n,\qquad c=p_{n+1}(a),\qquad
 z\in U(a,c)\cap V(b_n(a),a).
\]
Local constancy makes $G_n$ open. It contains $A_n$, because for $z\in A_n$ one has $a=z$. Hence the traces are dense.

Suppose $z\in\bigcap_n\overline{G_n}$. Eventually $z\in D_n$. Both labels are constant on a neighborhood of $z$, so $a_n=p_n(z)$ belongs to $F_n$, its successor is $a_{n+1}$, and $z$ belongs to the closures of both indicated neighborhoods. By \eqref{eq:previous}, comparing the first neighborhood at time $n$ with the second at time $n+1$ gives
\[
 z\in\overline{U(a_n,a_{n+1})}\cap\overline{V(a_n,a_{n+1})}
 \quad\text{eventually}.
\]
Thus $a_n=a_{n+1}$ eventually. The constant tail would give a point common to all $F_n$.
\end{proof}

\subsection{The space and its products}

Balogh's construction of a small Dowker space is the starting point.\cite{Balogh} The author previously obtained a submetrizable para-Lindel\"of example.\cite{Li} Sugawara gave hereditarily collectionwise normal screenable examples, one with the para-Lindel\"of property and another with a coarser metrizable topology.\cite{SugawaraI,SugawaraII} The following observation explains the role of simple families in these constructions.

\begin{lemma}\label{lem:partitions}
Fix a nonempty index set. All simple open families with these indices admit disjoint refinements if and only if, in every open subspace $O$, each discrete family of relatively closed sets with these indices expands to a disjoint open partition of $O$. Empty parts are allowed.
\end{lemma}
\begin{proof}
For a discrete closed family $(E_i)$ in $O$, put $U_i=O\setminus\bigcup_{j\ne i}E_j$. The union being removed is relatively closed by discreteness. This simple family covers $O$, and a disjoint refinement must include $E_i$ in its $i$th member. Conversely, in the open union $O$ of a simple family put
\[
 E_i=O\setminus\bigcup_{j\ne i}U_j .
\]
These relatively closed sets form a discrete family in $O$, since $U_i$ meets no $E_j$ for $j\ne i$. Moreover $U_i=O\setminus\bigcup_{j\ne i}E_j$ by simplicity. Thus a disjoint open partition of $O$ expanding the $E_i$ refines the $U_i$. \end{proof}

This partition occurs in the proof of Sugawara's Proposition~2.1 in the first paper and in Definition~2.2 and Claims~2.5--2.6 in the second.\cite{SugawaraI,SugawaraII} In particular Lemma~\ref{lem:selector} also applies to those ranked examples, giving the negative answers to Questions~5.3 and~5.4 by the rank argument below.

The following construction combines a coarser metrizable topology with hereditary screenability and hereditary para-Lindel\"ofness in the same example. We defer its proof to Appendix~\ref{sec:construction} so that the use of these features is visible first.

\begin{theorem}\label{thm:real}
There is a topology $\tau$ on $\R$ refining the Euclidean topology such that $X=(\R,\tau)$ is hereditarily normal and $X\times[0,1]$ is nonnormal. It has a rank $h$ for which
\begin{equation}\label{eq:meet}
 \{h\ge n\}\subseteq G_n\text{ and }G_n\text{ open for all }n
 \quad\Longrightarrow\quad \bigcap_n G_n\ne\varnothing .
\end{equation}
In every subspace, any indexed open family $(U_i)$ has an open refinement $(V_{n,i})_{n<\omega,i}$ with the same union and $V_{n,i}\subseteq U_i$. Each row is disjoint, and at every point of the union some neighborhood meets at most countably many indexed members. For simple families only row zero is needed.
\end{theorem}

In particular each subspace is collectionwise normal by Lemma~\ref{lem:partitions}, since a discrete family of closed sets can be expanded to a disjoint open partition. Each subspace is also screenable (an open cover admits an open refinement in countably many disjoint families) and para-Lindel\"of (a locally countable open refinement suffices). The identity to the ordinary line is a continuous bijection. The obstruction in \eqref{eq:meet} is of the kind used by Nyikos in Lemma~6.1.4 and Corollary~6.1.7 for scattered spaces.\cite{Nyikos} It is the simultaneous availability of hereditary dense traces that matters for Questions~5.3 and~5.4.

\begin{proof}[Proof of Theorem~\ref{thm:test}]
Use $X$ of Theorem~\ref{thm:real}. Lemma~\ref{lem:selector} applies to every subspace, since the rank restricts. But decreasing witnesses in \eqref{eq:dense} for the closed tails $\{h\ge n\}$ would contain these tails, by the isolated-point argument of Proposition~\ref{prop:rank}. This contradicts \eqref{eq:meet}. Hence $X\times S$ fails $\alpha$-normality by Theorem~\ref{thm:diagonal}.

More generally, for any normal Hausdorff $X$ with this failure, a Hausdorff $K$ containing a convergent sequence of infinite range cannot give an $\alpha$-normal product. Extract distinct terms different from the limit. Together with the limit they form a closed copy of $S$ by compactness and the Hausdorff property. Closed subspaces inherit $\alpha$-normality by restriction of the separating open sets.

An infinite sequentially compact $K$ supplies such a sequence by first choosing distinct points. In a sequential Hausdorff space without such a sequence, all convergent sequences are eventually constant. Every subset is then sequentially closed and hence closed, so $K$ is discrete. Conversely, for discrete $K$ the product is a disjoint sum of normal spaces and is therefore normal. This proves all equivalences.
\end{proof}

\appendix
\section{A refinement of the real line}\label{sec:construction}

We prove Theorem~\ref{thm:real} by arranging the points of the line in levels, following Balogh.\cite{Balogh} For each open family we assign a color and a countable list of indices to each point of its union. The colors give disjoint refinements for the families used in separation. For general families the lists bound the indices of the refinement near a point. We combine Li's selection argument with the use of complete neighborhoods and the comparison of colors in Sugawara's constructions.\cite{Li,SugawaraI,SugawaraII} The difficulty is to make the same list work at all the lower levels where a color is prescribed.

\subsection{The topology}

Write~$C=\R\times\N$, and fix a countable base~$\mathcal B$ of nonempty Euclidean open sets. As in Lemma~2.1 of Sugawara,\cite{SugawaraII} assign each real~$x$ a pair~$(b(x),h(x))\in C$ so that every fiber is nonmeager in every nonempty Euclidean open set. To do this, enumerate all triples consisting of a pair in~$C$, a member~$B$ of~$\mathcal B$, and a sequence~$(G_n)$ of dense Euclidean open sets. There are~$\cc$ triples, and each~$B\cap\bigcap_n G_n$ has size~$\cc$. Indeed, inside~$B$ start with a nondegenerate compact interval and at step~$n$ take two disjoint nondegenerate compact subintervals of each preceding interval, inside~$G_n$ and of length at most~$2^{-n}$. Distinct branches give distinct points. In order of the initial ordinal of size~$\cc$, assign a previously unused point of each intersection to the specified pair. Distribute the remaining points arbitrarily. Every meager set misses an intersection of countably many dense open sets, which proves the assertion. We call~$X_\beta=\{x:b(x)=\beta\}$ a column.

Well order the set of stages~$T=\mathcal P(\R)$ in order type~$2^{\cc}$, viewed as an initial ordinal. Every subset~$S$ of~$T$ of size at most~$\cc$ has a strict upper bound. Indeed, choose disjoint sets~$Z_s\subseteq\R$ of size~$\cc$ for~$s\in S$. On~$Z_s$ prescribe a subset different from every trace~$t\cap Z_s$ with~$t\le s$, of which there are fewer than~$2^{\cc}$. The union of the prescribed subsets lies above every~$s\in S$. There are~$2^{\cc}$ families of subsets of~$\R$ indexed by~$C$. Assign one to each stage so that each occurs~$2^{\cc}$ times, hence cofinally often.

We use the control maps of Definition~2.3 of Sugawara,\cite{SugawaraII} with both colors and lists as values. Put~$P=C\times[C]^{\le\aleph_0}$. Fix functions
\begin{equation*}
 p_{\beta,t}\colon\R\longrightarrow P \qquad (\beta\in\R,\ t\in T)
\end{equation*}
with the following property. Given countably many stages and, at each, a locally constant map to~$P$ on a Euclidean open domain, a single~$\beta$ makes all the corresponding~$p_{\beta,t}$ extend those maps.

As in Lemma~2.2 of Li,\cite{Li} each partial map is determined by the basic sets on which it is constant and their values. There are at most~$\cc$ such maps since~$|P|=\cc=\cc^{\aleph_0}$. For countable~$D\subseteq\R$ consider a table assigning partial maps to countably many subsets of~$D$. Again there are at most~$\cc$ choices of~$D$ and table together. Index them by~$\beta\in\R$. Read off~$p_{\beta,t}$ from the entry for~$t\cap D$, using a fixed default wherever undefined. Any countable collection of distinct stages has distinct traces on some countable~$D$, obtained by choosing one point of each pairwise symmetric difference. This gives the required property.

\paragraph{Finite tests.}
Suppose each stage~$r<t$ has supplied a family~$(U_r(i))_{i\in C}$ with union~$O_r$ and assigned to each~$x$ a pair~$(f_r(x),R_r(x))\in P$. A test at~$x$ before~$t$ is a finite set of pairs~$(r,i)$ with~$r<t$, $x\in U_r(i)$ and~$i\in R_r(x)$. A point~$z$ passes the test if for each such pair
\begin{equation}\label{eq:real-pass}
 z\in O_r,\qquad f_r(z)=f_r(x),\qquad i\in R_r(z)\subseteq R_r(x)\,.
\end{equation}
Declare~$V$ open before~$t$ if every~$x\in V$ has a Euclidean neighborhood~$Q\in\mathcal B$ and a test at~$x$ before~$t$ such that
\begin{equation*}
 z\in Q,\quad h(z)<h(x),\quad z\text{ passes the test}\quad\Longrightarrow\quad z\in V\,.
\end{equation*}
This defines a topology. Unions follow pointwise, and for intersections we unite the tests and take a smaller basic neighborhood. The empty test admits every Euclidean open set.

\paragraph{Choosing colors and lists.}
At stage~$t$ retain the assigned family if all its members are open before~$t$. Otherwise replace every member by~$\R$. Write~$U_t(i)$ for the resulting sets and~$O_t$ for their union. Call a family \emph{simple} if membership in two distinctly indexed sets implies membership in every set. Define
\begin{equation*}
 E_t(i)=
 \begin{cases}
 U_t(i)&\text{if the family is simple},\\
 O_t&\text{otherwise}.
 \end{cases}
\end{equation*}
Thus~$(E_t(i))_{i\in C}$ is always simple and its members are open before~$t$.

For~$x\in O_t$ choose~$j$ with~$x\in U_t(j)$ and read~$(a,L)=p_{b(x),t}(x)$. Set
\begin{equation*}
 f_t(x)=
 \begin{cases}a&x\in E_t(a),\\ j&\text{otherwise},\end{cases}
 \qquad
 R_t(x)=
 \begin{cases}L&x\in\bigcup_{i\in L}U_t(i),\\ \{j\}&\text{otherwise}.\end{cases}
\end{equation*}
In particular~$x\in E_t(f_t(x))$. Fix an index~$o_t(x)\in R_t(x)$ with~$x\in U_t(o_t(x))$. A single such membership suffices to retain an entire proposed list. Use fixed defaults outside~$O_t$.

The recursion only uses data from preceding stages. After all stages take the topology~$\tau$ given by the same local rule, allowing finite tests from all of~$T$. The identity from~$X=(\R,\tau)$ onto the Euclidean line is continuous. The empty test also shows that the sets
\begin{equation*}
 L_n=\{z:h(z)<n\},\qquad \{x\}\cup L_{h(x)}
\end{equation*}
are~$\tau$-open. Every~$C$-indexed family of~$\tau$-open sets is retained at some stage. Choose a witnessing test for each point in each member. Together they use at most~$\cc$ stages, so any occurrence beyond all these stages suffices.

\subsection{Refinements in subspaces}

For an indexed open family~$(U_i)$ we seek open~$V_i\subseteq U_i$ with the same union, locally countable by indices at every point of that union, and pairwise disjoint when~$(U_i)$ is simple. In this subsection openness refers to~$\tau$ or the indicated subspace.

First take~$U_i=U_t(i)$ on~$X$. For a simple family use the color classes of~$f_t$ in~$O_t$. They refine the family and are open by the single test pair~$(t,o_t(x))$ at each of their points~$x$. The class of~$x$ is then a neighborhood meeting only itself. For other families put
\begin{equation*}
 V_i=\{x\in U_t(i):i\in R_t(x)\},\qquad N_x=\{z\in O_t:R_t(z)\subseteq R_t(x)\}\quad(x\in O_t)\,.
\end{equation*}
The sets~$V_i$ cover~$O_t$ by the choice of~$o_t$. At~$x\in V_i$ add~$(t,i)$ to a test witnessing openness of~$U_t(i)$ before~$t$. This proves that~$V_i$ is open. At every~$z\in N_x$ the test pair~$(t,o_t(z))$ proves openness of~$N_x$ by transitivity of inclusion. If~$V_i$ meets~$N_x$ then~$i\in R_t(x)$.

For an arbitrary index set, the empty union needs only empty sets. Otherwise choose one member through each point of the union and let~$J$ be the set of chosen indices. Since~$|J|\le\cc$, place the chosen members at distinct indices in~$C$. Use the empty set for the remaining indices unless the original family is simple. In that case use~$\bigcup_{i\ne j}(U_i\cap U_j)$ at each remaining index. This open set lies in every original member, and the resulting family is simple. Refine on~$C$, merge all sets at the remaining indices into one chosen member of the refinement and use empty sets for the omitted original indices. This preserves disjointness when required. The indices seen by each witnessing neighborhood are still countable, being the image of a countable set.

For a family on~$Y\subseteq X$ take ambient open extensions. If the given family is simple, add to every extension the union of all pairwise intersections of distinctly indexed extensions. This makes the family simple on~$X$ and does not change any trace on~$Y$. Restrict the ambient refinement and its local witnesses to~$Y$. In particular, applying the simple case to the complements of two disjoint closed subsets of~$Y$ gives a disjoint open partition separating them. Since~$X$ is Hausdorff, every~$Y$ is~$T_4$.

To obtain disjoint rows with the same local countability, keep the simple case in row zero alone. Otherwise choose~$i(y)$ with~$y\in V_{i(y)}$ on the union~$O$ of the refinement in~$Y$. For each~$n$ the family
\begin{equation*}
 B_i^n=(Y\cap L_n)\cup\{y\in O:h(y)=n,\ i(y)=i\}
\end{equation*}
is open by the height neighborhoods and simple by uniqueness at height~$n$. Let~$(W_i^n)_i$ be its disjoint refinement with the same union. The sets~$W_i^n\cap V_i$ cover~$O$, since each~$y\in O$ of height~$n$ must be in~$W_{i(y)}^n$. If a neighborhood meets~$V_i$ only for~$i$ in a countable set~$J'$, it meets the new family only at pairs in~$\N\times J'$. This gives screenability and the para-Lindel\"of property in every subspace.

\subsection{Complete tests}

We now turn to the closed tails~$X\setminus L_n$. To put a lower point~$z$ in a specified open set containing a higher point~$x$, we arrange that passing each initial part of a test ensures the memberships needed at the next stage. We use the finite index conditions in Sugawara's first construction, equation~(3.2), together with the basic open restriction in the completion argument of his second, Lemma~4.2.\cite{SugawaraI,SugawaraII}

For a test at~$x$, let~$K$ be its set of stages and~$B_r$ the set of indices paired with~$r$. Call it complete on~$Q\ni x$ if for each~$r\in K$, every~$z\in Q$ of lower height passing the part strictly before~$r$ belongs to
\begin{equation*}
 E_r(f_r(x))\cap\bigcap_{i\in B_r}U_r(i)\,.
\end{equation*}
Every witness of openness before~$t$ can be completed by enlarging its test and shrinking its basic neighborhood, still before~$t$. Indeed, argue by induction on~$t$. For each original pair~$(r,i)$ the set~$E_r(f_r(x))\cap U_r(i)$ contains~$x$ and is open before~$r$. By induction choose a complete witness there. Adjoin all these finitely many tests to the original one and shrink inside all the neighborhoods. For each original pair the preceding part now contains its entire added test. For each added pair the preceding part contains its old preceding part. These observations prove completeness, including when the original test is empty.

For every~$t$ and~$x\in O_t$ fix a complete witness before~$t$ for membership in
\begin{equation}\label{eq:real-target}
 E_t(f_t(x))\cap U_t(o_t(x))\,.
\end{equation}
Denote its basic neighborhood, support and index sets by~$Q_t(x)$, $K_t(x)$ and~$B_{t,r}(x)$, respectively, with~$B_{t,r}(x)=\varnothing$ off the support.

\begin{lemma}\label{lem:real-transfer}
Let~$x\in O_t$, $z\in Q_t(x)$ and~$h(z)<h(x)$. Suppose that for each~$r\in K_t(x)$,
\begin{equation*}
 p_{b(z),r}(z)=(f_r(x),J_r),\qquad B_{t,r}(x)\subseteq J_r\subseteq R_r(x)\,.
\end{equation*}
Then~$z$ belongs to the set in~\eqref{eq:real-target}.
\end{lemma}
\begin{proof}
Read the support in order. Once~$z$ has passed the preceding part, completeness puts it in~$E_r(f_r(x))$ and in every~$U_r(i)$ with~$i\in B_{t,r}(x)$. This last index set is nonempty on the support. Thus both prescriptions are retained and~\eqref{eq:real-pass} holds at~$r$. Passing the whole test gives~\eqref{eq:real-target}.
\end{proof}

\subsection{Selecting the centers of the tests}

The reflection argument below takes its cue from Sugawara's Reflection Lemma~4.2.\cite{SugawaraI} At a countable set of stages we will prescribe one list~$I_r$ per stage on open subsets of the line. A center~$y$ may have exactly the right earlier lists but have~$o_t(y)\notin I_t$. We need a replacement~$x$ whose index belongs to~$I_t$ and whose earlier tests still allow the prescribed lists. To compare colors of different replacements, fix an injection~$d\colon C\to T$ and record
\begin{equation*}
 A_t(x)=K_t(x)\cup\{t\}\cup\{d(f_r(x)):r\in K_t(x)\cup\{t\}\}\,.
\end{equation*}
The codes~$d(f_r(x))$ need not precede~$t$.

\begin{lemma}\label{lem:real-select}
Every countable subset of~$T$ is contained in a countable~$M\subseteq T$ with~$\Gamma=d^{-1}(M)\ne\varnothing$ and countable lists~$I_r\subseteq C$ for~$r\in M$ having the following property. Let~$t\in M$, $y\in O_t$ and~$H\subseteq K_t(y)\cap M$ satisfy~$R_r(y)=I_r$ for~$r\in H$. For every finite~$F\subseteq T$ there exists~$x\in O_t$ with~$h(x)=h(y)$, $Q_t(x)=Q_t(y)$ and
\begin{equation*}
 K_t(x)\cap M=K_t(y)\cap M,\qquad A_t(x)\cap F\subseteq M\,.
\end{equation*}
The same~$x$ satisfies
\begin{equation*}
 o_t(x)\in I_t,\qquad B_{t,r}(x)\subseteq I_r\subseteq R_r(x)\quad(r\in H)\,.
\end{equation*}
At each~$r\in\{t\}\cup(K_t(x)\cap M)$, if either~$f_r(x)$ or~$f_r(y)$ belongs to~$\Gamma$, the two colors coincide.
\end{lemma}

\begin{proof}
We adapt the simultaneous selection in Li's Lemmas~3.4 and~3.5.\cite{Li} A finite choice of indices at stage~$r$ must be made before the whole list~$I_r$ is known. We first describe which requirements can survive every subsequent choice of that list.

\emph{Feasibility.} A requirement~$(t,H,S,W)$ consists of a stage, a finite set~$H$ of earlier stages, a finite~$S\subseteq T$ and a set~$W\subseteq O_t$ of possible centers. Define feasibility recursively on~$|H|$. If~$H=\varnothing$, require that for each countable~$Z\subseteq T$ there exists~$x\in W$ with~$A_t(x)\cap Z\subseteq S$. Otherwise, for~$r=\min H$, require that for every countable~$Z\subseteq T$ there are finite sets~$D\subseteq T\setminus Z$ and~$J\subseteq C$ such that for every countable~$L\subseteq C$ the successor
\begin{equation*}
 (t,H\setminus\{r\},S\cup D,W'),\qquad W'=\{x\in W:B_{t,r}(x)\subseteq J,\ L\subseteq R_r(x)\}
\end{equation*}
is feasible. Thus~$D$ reserves additional elements allowed in~$A_t(x)$, and~$J$ bounds the indices required at~$r$.

\emph{Countable closure.} For each requirement fix a countable~$Z$ witnessing failure of its defining condition if possible, taking~$\varnothing$ otherwise. For each nonterminal requirement and each finite~$D,J$ also fix a countable~$L$ yielding an infeasible successor if possible, again taking~$\varnothing$ otherwise.

Consider pairs~$N=(N_T,N_C)$ of countable subsets of~$T$ and~$C$, ordered by componentwise inclusion. A requirement is internal to~$N$ if~$t,W\in N_T$ and~$H\cup S\subseteq N_T$. Here~$W$ itself is an element of~$T=\mathcal P(\R)$. Close a pair under the following additions.
\begin{enumerate}
\item For each internal requirement add the elements of its chosen~$Z$ to~$N_T$.
\item For each internal nonterminal requirement and finite sets~$D\subseteq N_T$ and $J\subseteq N_C$, add the elements of the chosen~$L$ to~$N_C$ and the resulting~$W'$ to~$N_T$.
\item For~$t\in N_T$ and finite~$S\subseteq N_T$, partition~$O_t$ by~$h(x)$, $Q_t(x)$ and the truth values of
\begin{equation*}
 r\in K_t(x),\qquad d(f_r(x))=s \qquad (r,s\in S)\,.
\end{equation*}
Add each class as an element of~$N_T$.
\end{enumerate}
Each round makes only countably many additions. Since the rules use finitely many elements of the pair as inputs and all choices are fixed, iteration through~$\N$ gives a monotone closure. Start with the given stages and the code of a fixed color in the first component, and the empty second component. Write~$M^0$ for its closure and~$M=M^0_T$.

\emph{Testing feasibility.} Suppose for now that~$(N_r)_{r\in M}$ is any increasing family of closed pairs containing~$M^0$, and write~$I_r=(N_r)_C$. Let a requirement with~$H\subseteq M$ be internal to a closed pair~$N$. We claim it is feasible if some~$y\in W$ satisfies~$A_t(y)\cap N_T\subseteq S$ and
\begin{equation*}
 N\subseteq N_r,\quad R_r(y)=I_r\quad(r\in H)\,.
\end{equation*}
For~$H=\varnothing$, $y$ works for the chosen~$Z\subseteq N_T$, so that~$Z$ cannot witness failure. Otherwise put~$r=\min H$ and take
\begin{equation*}
 D=(A_t(y)\cap (N_r)_T)\setminus S,\qquad J=B_{t,r}(y)\,.
\end{equation*}
Then~$D$ misses the chosen~$Z\subseteq N_T$, and~$J\subseteq R_r(y)=I_r$. By the second closure rule in~$N_r$, the chosen~$L$ is contained in~$I_r$ and~$W'\in(N_r)_T$. Hence~$y\in W'$ and the successor is internal to~$N_r$. All elements of~$A_t(y)$ in~$(N_r)_T$ belong to~$S\cup D$. Since all remaining pairs contain~$N_r$, induction gives feasibility of this successor. By the choice of~$L$, every countable~$L$ works for these~$D,J$. By the choice of~$Z$, the defining condition holds for all countable~$Z$.

\emph{Choosing the lists.} Take countably infinitely many copies of every feasible requirement internal to~$M^0$ and give all copies distinct natural numbers. Process stages~$r\in M$ in order and the participating copies at each stage in order of their numbers. A copy participates at the stages of its original~$H$ and finally at~$t$. At each move let~$Z$ consist of~$M$ and all earlier reservations~$D$, including those already made at this stage. It is countable.

At a stage in~$H$ choose~$D,J$ by feasibility of the current requirement, leaving~$L$ unspecified. At the final stage choose~$x$ by the terminal condition for the current~$S,W$ and reserve~$D=A_t(x)\setminus S$, $J=\{o_t(x)\}$. After all moves at~$r$, form~$N_r$ by closing~$M^0$ together with all reservations~$D,J$ in their respective components up to and including stage~$r$. Set~$I_r=(N_r)_C$ and pass to the waiting successors with~$L=I_r$. These remain feasible, and no choice uses a list before it is defined. The pairs~$N_r$ are increasing by monotonicity of closure.

For each copy, the final~$x$ lies in its original~$W$, with~$o_t(x)\in I_t$. At each original~$r\in H$ the restriction to~$W'$ and the inclusion~$J\subseteq I_r$ give~$B_{t,r}(x)\subseteq I_r\subseteq R_r(x)$. Outside the original~$S$, all elements of~$A_t(x)$ were reserved by this copy. They therefore avoid~$M$ and are disjoint from the corresponding sets for other copies.

Finally, for the given~$t,y,H$ put~$S=A_t(y)\cap M$ and let~$W$ be the class of~$y$ from the third closure rule. The requirement is internal to~$M^0$ and feasible by the claim with~$N=M^0$. At most finitely many copies have~$(A_t(x)\setminus S)\cap F\ne\varnothing$. Choose any other copy. Every element of~$A_t(x)$ or~$A_t(y)$ in~$M$ lies in~$S$. Thus the recorded support memberships give equality of the supports in~$M$. At each such stage and at~$t$, a color code in~$M$ for either point is in~$S$, so its recorded equality and injectivity of~$d$ give the color assertion.
\end{proof}

\subsection{A common column}

The next argument adapts the choice of partial maps and patches in Lemmas~6.3 and~6.4 of Sugawara.\cite{SugawaraII} Here the patch must also preserve a countable list of indices.

We show that for any countable set of stages with~$O_t=X$ there is one point whose colors and lists at each of these stages recur at arbitrarily large heights. Until the end of the recurrence argument, open sets, boundaries and category refer to the Euclidean topology unless otherwise indicated. We use the category argument of Sections~6 and~7 of Sugawara's submetrizable construction.\cite{SugawaraII}

Call~$W$ \emph{large on} a nonempty open~$G$ if~$W\cap V\cap\{h>m\}$ is nonmeager for every nonempty open~$V\subseteq G$ and every~$m\in\N$. Call~$W$ \emph{thin} if it is large on no such~$G$. Removing finitely many thin sets and a meager set preserves largeness on~$G$. Indeed, given~$V,m$, for each thin set in turn shrink~$V$ to a nonempty open subset and raise~$m$ until the portion of that set in~$V\cap\{h>m\}$ is meager. The remaining portion of~$W$ there is still nonmeager. Every column is large on every nonempty open set by the choice of the fibers.

Apply Lemma~\ref{lem:real-select} to the given countable set of stages. For~$t\in M$ we recursively choose open~$D_t$ and locally constant~$g_t\colon D_t\to\Gamma$. Write
\begin{equation*}
 \Delta_t=\{z\in D_t:z\notin O_t\ \text{or}\ (f_t(z),R_t(z))\ne(g_t(z),I_t)\}\,.
\end{equation*}
When choosing~$D_t,g_t$ we have available the set
\begin{equation*}
 Y_t=O_t\setminus\bigcup_{\substack{r\in M\\r<t}}\Delta_r\,.
\end{equation*}
Choose a maximal disjoint family of basic open sets~$G$ with the following property. There are~$c\in\Gamma$ and~$W\subseteq Y_t\cap G$ large on~$G$ such that~$W\cap\{f_t=a\}$ is thin for each~$a\in\Gamma\setminus\{c\}$. We can take the eligible basic sets in order, keeping each one disjoint from those already kept. Let~$D_t$ be the union of the selected sets. For each of them fix witnesses~$W,c$ and put~$g_t=c$ there.

The remainder~$Y_t\setminus D_t$ is thin. Otherwise it is large on some nonempty open~$V$, necessarily disjoint from~$D_t$. Intersect the remainder with~$V$. If one of its color classes for~$a\in\Gamma$ is large on a smaller basic set, use just that class there with~$c=a$. Otherwise all these classes are thin, since an open set witnessing largeness of a subset of~$V$ must meet~$V$. Any basic set inside~$V$ then works with any~$c\in\Gamma$. Both cases contradict maximality.

\begin{lemma}\label{lem:real-column}
There is~$\beta\in\R$ such that~$X_\beta\cap\Delta_t$ is meager for every~$t\in M$.
\end{lemma}
\begin{proof}
Prescribe~$(g_t,I_t)$ on~$D_t$ for each~$t\in M$. We supplement these prescriptions so that a column realizing them satisfies the following countably many requirements. For each~$t\in M$, each basic~$B$ inside one of its chosen sets~$G$, and each~$m\in\N$, there must be a nonempty open~$P'\subseteq B$ with
\begin{equation}\label{eq:real-patch}
 P'\cap X_\beta\cap\{h\le m\}\cap\Delta_t=\varnothing\,.
\end{equation}
Treat the requirements in a sequence. At each finite step keep a finite~$F\subseteq T$, initially empty, containing all stages used for supplements so far.

Fix a requirement and the witnesses~$W,c$ for~$G$. In any nonempty open~$V\subseteq B$ choose~$y\in W\cap V$ with~$h(y)>m$, avoiding the sets
\begin{equation*}
 Y_r\setminus D_r\quad(r\in M\cap F),\qquad
 W\cap\{f_t=a\}\quad(a\in\Gamma\setminus\{c\},\ d(a)\in F)
\end{equation*}
and all boundaries~$\partial D_r$ for~$r\in M$. The displayed exclusions are finitely many thin sets, and the boundaries have meager union.

For~$r\in K_t(y)\cap M$ the test at~$y$ gives~$y\in O_r$, and~$y\in Y_t$ implies~$y\in Y_r$ since~$r<t$. Put
\begin{equation*}
 H=\{r\in K_t(y)\cap M:y\in D_r\}\,.
\end{equation*}
Every~$r\in K_t(y)\cap M\cap F$ lies in~$H$. For~$r\in H$ we have~$y\notin\Delta_r$, so~$R_r(y)=I_r$ and~$f_r(y)=g_r(y)\in\Gamma$.

Apply Lemma~\ref{lem:real-select} with this~$H,F$ to obtain~$x$. We have~$f_r(x)=g_r(y)$ for~$r\in H$, and
\begin{equation}\label{eq:real-fresh}
 (K_t(x)\setminus H)\cap F=\varnothing,\qquad
 d(f_t(x))\in F\ \Longrightarrow\ f_t(x)=c\,.
\end{equation}
Indeed, any support stage in~$F$ belongs to~$M$ and hence to the support of~$y$, placing it in~$H$. If~$d(f_t(x))\in F$, that code belongs to~$M$, so~$f_t(x)=f_t(y)\in\Gamma$. Our exclusions at~$y$ leave only~$c$ in this case.

Shrink~$V$ around~$y$ inside~$Q_t(y)=Q_t(x)$. Take the smaller open set inside~$\{g_r=f_r(x)\}$ for every~$r\in H$ and disjoint from~$D_r$ for every~$r\in(K_t(x)\cap M)\setminus H$. This is possible by local constancy, equality of the supports in~$M$ and boundary avoidance at~$y$. For every~$r\in K_t(x)\setminus H$ prescribe the constant pair~$(f_r(x),R_r(x))$ there. By~\eqref{eq:real-fresh} none of these stages has an earlier supplement, and for~$r\in M$ the new prescription is disjoint in domain from the original one. Enlarge~$F$ by~$A_t(x)$.

Make this choice first with~$V=B$ and then inside the smaller open set just obtained. Let~$P'$ be the second smaller set and~$x_1,x_2$ the two centers. Since~$d(f_t(x_1))$ was included in~$F$ before the second choice, equality of the two colors at~$t$ forces both to be~$c$ by~\eqref{eq:real-fresh}. Keep the enlarged~$F$ for the next requirement.

After all choices, the prescriptions at each stage form a locally constant map on an open domain, and only countably many stages occur. Take a single~$\beta$ realizing them. For~$z\in P'\cap X_\beta$ of height at most~$m$, apply Lemma~\ref{lem:real-transfer} to each center. Indeed, each center has height greater than~$m$ and its basic neighborhood contains~$P'$. On its set~$H$ the proposed list is~$I_r$, between the required bounds by Lemma~\ref{lem:real-select}, and the color is that of the center. Elsewhere on its support we copied its pair. Consequently
\begin{equation*}
 z\in E_t(f_t(x_j))\cap U_t(o_t(x_j))\qquad(j=1,2)\,.
\end{equation*}
If the colors differ, simplicity of~$(E_t(i))_i$ gives~$z\in E_t(c)$. Equal colors give the same membership directly. Since~$o_t(x_1)\in I_t$, the list~$I_t$ also has an eligible index at~$z$. Thus the original prescription~$(c,I_t)$ is retained, proving~\eqref{eq:real-patch}.

For fixed~$t,m$ every nonempty open set either misses~$D_t$ or contains a basic~$B$ as above, hence a nonempty open~$P'$ satisfying~\eqref{eq:real-patch}. The exceptions in~$X_\beta\cap\Delta_t$ of height at most~$m$ are therefore nowhere dense. Take the union over~$m$.
\end{proof}

\paragraph{Recurrence.}
Let~$(t_n)_{n\in\N}$ be any sequence with~$O_{t_n}=X$, and use its range as the initial countable set of stages. For~$\beta$ given by Lemma~\ref{lem:real-column}, the set~$Z=X_\beta\setminus\bigcup_{r\in M}\Delta_r$ is large on every nonempty Euclidean open set. It lies in every~$Y_{t_n}$. Since~$Y_{t_n}\setminus D_{t_n}$ is thin, each~$D_{t_n}$ is dense. Their complements have meager union, so take~$z\in Z\cap\bigcap_n D_{t_n}$. For each~$n$ the open set on which~$g_{t_n}$ has value~$g_{t_n}(z)$ contains points of~$Z$ of arbitrarily large height. At any such point~$y$,
\begin{equation*}
 (f_{t_n}(y),R_{t_n}(y))=(g_{t_n}(z),I_{t_n})=(f_{t_n}(z),R_{t_n}(z))\,.
\end{equation*}

\begin{proof}[Proof of Theorem~\ref{thm:real}]
We return to the topology~$\tau$. It remains to verify the obstruction given by the tails~$F_n=X\setminus L_n$. Let~$G_n$ be arbitrary~$\tau$-open sets containing~$F_n$. Fix distinct~$i_0,i_1\in C$. For each~$n$ take a stage~$t_n$ retaining the simple family with~$L_n$ at~$i_0$, $G_n$ at~$i_1$ and~$L_n\cap G_n$ elsewhere. Each~$O_{t_n}=X$. Take~$z$ as in the recurrence argument. For each~$n$ choose~$y$ with~$h(y)\ge n$ and~$f_{t_n}(y)=f_{t_n}(z)$. Only~$i_1$ is eligible at~$y$, so~$f_{t_n}(z)=i_1$ and~$z\in G_n$. Thus~$\bigcap_n F_n=\varnothing$ while~$z\in\bigcap_n G_n\subseteq\bigcap_n\overline{G_n}$.

In~$X\times[0,1]$ the set~$A=\bigcup_n F_n\times\{\frac{1}{n+1}\}$ is closed, since over the neighborhood~$L_{h(x)+1}$ of each~$x$ only finitely many of its closed slices occur. Slicing any open neighborhood of~$A$ at~$\frac{1}{n+1}$ gives an open expansion of the tails. For a common point~$z$ of the slices the neighborhood has~$(z,0)$ in its closure. Hence~$A$ and the zero slice have no disjoint open neighborhoods.
\end{proof}

\clearpage
\section*{Formal proofs and reproducibility}\label{sec:index}

The \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology}{Lean repository} includes the sources, a dependency lock and an axiom audit. The links below refer to fixed revisions, using the original Goldbach files where available. The development uses Lean 4.36.0 and Mathlib. To reproduce it run \texttt{lake exe cache get}, \texttt{lake build Paper}, then \texttt{lake env lean Audit.lean}. The audit checks 83 declarations. Their only axioms are propositional extensionality, classical choice and quotient soundness.

The formal statements use explicit combinatorial hypotheses in place of cardinal equalities. They include the deductions from Martin's axiom and the height condition. The implication from PFA to MA is external.\cite{PFA} Countable paracompactness is encoded by its closed-set criterion. The index set for the power is $\Pow(I)$, of size $\lambda$. The formal real line uses a type in bijection with $\R$ to keep its two topologies separate.

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l l l@{}}
\toprule
Result & Argument & Linked proofs\\
\midrule
\ref{thm:order} & Inclusion and the antichain & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Antichain.lean\#L30-L122}{order}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Antichain.lean\#L124-L140}{antichain}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L2120-L2132}{MA}\\
\ref{thm:large} & Size and the tree hypothesis & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L2104-L2118}{size}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L971-L976}{height}\\
\ref{thm:test} & One space for all factors & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper.lean\#L14-L49}{tester}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper.lean\#L51-L67}{joint}\\
\ref{lem:inputs} & Pseudointersections & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L202-L221}{arithmetic}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L335-L432}{thinning}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L556-L573}{MA}\\
\ref{lem:tree} & Tree bases & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L595-L613}{definition}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L951-L976}{base tree}\\
\ref{lem:codes} & Eventually different codes & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L251-L282}{diagonal}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L2155-L2178}{codes}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L2189-L2192}{powers}\\
\ref{thm:host} & Dense set and closed copies & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1214-L1264}{density}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1581-L1593}{copies}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L2057-L2065}{space}\\
\ref{lem:windows} & Finite intervals & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L47-L69}{tables}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1105-L1134}{windows}\\
\S\,\ref{sec:host} & Subsequence extraction & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1307-L1406}{sparse}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1461-L1500}{strings}\\
\ref{lem:factor} & Ultrafilters and the product & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1765-L1819}{step}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/14cf1af9234b9b7cc7fbeb12be52e194e5d4dcbe/lean/Conjectures/BookProblems/SeparablePowers.lean\#L1900-L1911}{factor}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/SmallCore.lean\#L140-L169}{product}\\
\S\,\ref{sec:rigid} & Small witnesses & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/SmallCore.lean\#L55-L64}{common part}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/SmallCore.lean\#L111-L136}{hull}\\
\ref{lem:trace} & Extending traces & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Traces.lean\#L18-L45}{trace maps}\\
\ref{lem:block} & Fresh blocks and protection & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Diagonal.lean\#L12-L52}{obstruction}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Fresh.lean\#L10-L32}{recursion}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Diagonal.lean\#L56-L114}{blocks}\\
\S\,\ref{sec:rigid} & Optimal bounds & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Weight.lean\#L38-L74}{cardinals}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Multiplicity.lean\#L13-L53}{types}\\
\S\,\ref{sec:traces} & Weak properties & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f6379ae5225f568a12bfa98521103efebe069ea7/lean/Conjectures/BookProblems/AlphaDowkerProduct.lean\#L30-L43}{definitions}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Monotone.lean\#L20-L46}{decrease}\\
\ref{lem:diagonal} & Simultaneous tests & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Monotone.lean\#L83-L133}{diagonal}\\
\ref{thm:meta} & Question 5.5, first part & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Residual.lean\#L11-L23}{removal}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Residual.lean\#L25-L45}{traces}\\
\ref{thm:hered} & Hereditary normality & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Residual.lean\#L47-L77}{separation}\\
\ref{thm:diagonal} & Discrete levels & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Monotone.lean\#L147-L180}{discrete cover}\\
\ref{prop:rank} & Ranks and closed tails & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Monotone.lean\#L195-L230}{tails}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Monotone.lean\#L235-L280}{majorant}\\
\ref{lem:selector} & Eventual equality & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f6379ae5225f568a12bfa98521103efebe069ea7/lean/Conjectures/BookProblems/AlphaDowkerProduct.lean\#L89-L155}{paths}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f6379ae5225f568a12bfa98521103efebe069ea7/lean/Conjectures/BookProblems/AlphaDowkerProduct.lean\#L223-L288}{indexed}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Selector.lean\#L16-L119}{simple}\\
\ref{lem:partitions} & Disjoint partitions & \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Partitions.lean\#L24-L76}{equivalence}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/Partitions.lean\#L78-L83}{subspaces}\\
\ref{thm:real} & Construction and refinements & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L313-L369}{data}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L2227-L2360}{indices}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L2362-L2419}{subspaces}\\
\ref{lem:real-transfer} & Completion and transfer & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L412-L542}{transfer}\\
\ref{lem:real-select} & Selection and reflection & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L603-L701}{selection}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L941-L1029}{reflection}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L1313-L1376}{lists}\\
\ref{lem:real-column} & Common column & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L1907-L2006}{column}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L2010-L2036}{recurrence}\\
\ref{thm:real} & Open tails and screening & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L2108-L2132}{obstruction}, \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/3159cfc531b0d3d1e47b6a50157844b4d6a7a922/lean/Conjectures/BookProblems/HereditaryRealDowker.lean\#L2442-L2528}{screening}\\
\ref{thm:test} & Weak normality of products & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f6379ae5225f568a12bfa98521103efebe069ea7/lean/Conjectures/BookProblems/AlphaDowkerProduct.lean\#L381-L402}{example}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/TestFactor.lean\#L20-L60}{closed copy}, \href{https://github.com/CARL-JOSEPH-LEE/products-in-set-theoretic-topology/blob/1d5253c6d185a0495f0c7e3ec4ea8472da3f2722/Paper/TestFactor.lean\#L89-L115}{factors}\\
\bottomrule
\end{tabular}
\end{center}

\clearpage
\section*{Acknowledgments}
I thank \href{https://www.goldbach.tech/}{Our Goldbach Community} for its public archive of formal proofs and its verification infrastructure. The factor construction in Lemma~\ref{lem:factor} follows van Douwen. Its Lean implementation adapts the proof developed under the direction of Evgenii Pavlov in \href{https://github.com/DRMacIver/topology-by-example/blob/50b6c627fbb4ab150d6a2d0d4b7b02530a4c3f72/lean/TopologyByExample/OpenProblems/Resolved/VanDouwenProduct.lean\#L35-L301}{\emph{Topology by Example}}. The original attribution and license are preserved.

\paragraph{Use of artificial intelligence.}
OpenAI Codex carried out most of the mathematical development, formalization, literature search, writing and iterative review. The human contributor directed the project and reviewed part of the work. Lean checks the formal statements. The historical attributions and the correspondence between those statements and the questions in the literature require separate judgment.

\end{document}